\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{remark}{Remark}[section]
\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\ii}{\mathrm{i}}
\newcommand{\Bfun}{\mathrm{B}}

\def\t{\text}
\def\f{\frac}
\def\bi{\binom}
\DeclareMathOperator{\Li}{Li}
\DeclareMathOperator{\Rea}{Re}
\DeclareMathOperator{\Ima}{Im}
\hypersetup{pdftitle={On several series involving binomial coefficients},
 pdfauthor={Zhi-Wei Sun}}

\begin{document}
\hbox{Preprint, {\tt hexagon:2612.09505}}
\medskip

\title[Series involving binomial coefficients]
{On several series involving binomial~coefficients}
\author{Zhi-Wei Sun}
\address{School of Mathematics, Nanjing University, Nanjing 210093, People's~Republic of China}
\email{zwsun@nju.edu.cn}
\keywords{Binomial coefficients, harmonic numbers, Dirichlet $L$-values,
multiple polylogarithms, elliptic integrals, Domb numbers.
\newline \indent Supported by the National Natural Science Foundation of China (grant no. 12371004).}

\begin{abstract}
We prove several conjectural identities involving binomial
coefficients. In particular, we obtain
$$ \sum_{k=1}^\infty\frac{10k-3}{(2k-1)k^2 3^k\binom{2k}k\binom{3k}k}
 =\frac{L_2}2\ \ \text{and}\ \ 
 \sum_{k=1}^\infty\frac{(4k-1)3^k}{(2k-1)k^2\binom{2k}k\binom{3k}k}
 =2L_2,$$
where $L_2=\sum_{k\ge1}(\frac k3)/k^2$ and $(\frac k3)$ is the
Legendre symbol. The ratio of successive terms in the first series
tends to $1/81$, and the series provides the current fastest algorithm to compute the constant
$L_2$. We also use a cubic transformation of complete
elliptic integrals to evaluate two series involving the polynomials
$W_n(x)$, and prove two conjectural identities for $1/\pi^2$ by telescoping
in two indices. 
\end{abstract}
\maketitle

\section{Introduction}

Let $\chi_{-3}(m)=\left(\frac m3\right)$ be the nonprincipal Dirichlet
character modulo $3$, where $(\frac{\cdot}{3})$ is the Legendre
symbol. For $s=2,3$, we write
\[
 L_s:=L(s,\chi_{-3})=\sum_{n=0}^\infty
 \left(\frac1{(3n+1)^s}-\frac1{(3n+2)^s}\right).
\]
In 2010 the author conjectured that
\begin{align*}
 \sum_{k=1}^\infty\frac{(15k-4)(-27)^{k-1}}{k^3\binom{2k}k^2\binom{3k}k}
 &=L_2,\\
 \sum_{k=1}^\infty\frac{(5k-1)(-144)^k}{k^3\binom{2k}k^2\binom{4k}{2k}}
 &=-\frac{45}2 L_2
\end{align*}
(see \cite[Conjecture~1.4, (1.21)]{S11}, with the first equality
divided by $-27$). Kh.~Hessami Pilehrood and T.~Hessami Pilehrood
\cite[p.~10]{HP} proved the first identity. J.~Guillera and
M.~Rogers \cite[Theorem~3, (59) and (60)]{GR} proved both. 
The author's conjectural identity
$$\sum_{k=1}^\infty\f{48^k}{k(2k-1)\bi{2k}k\bi{4k}{2k}}=\f{15}2L_2$$
(cf. \cite{S15}) was confirmed by K. C. Au \cite{Au22}.
In 2024, F.~Calegari, V.~Dimitrov and Y.~Tang \cite{CDT}
proved that $L_2$ is irrational. 

For $n\in\N=\{0,1,2,\ldots\}$, we put
\[
 C_n=\binom{2n}n\binom{3n}n=\frac{(3n)!}{(n!)^3}=
 27^n\frac{(1/3)_n(2/3)_n}{(n!)^2}\ \text{and}\ H_n=\sum_{0<k\le n}\frac1k,
\]
where $(x)_0=1$ and $(x)_n=\prod_{k=0}^{n-1}(x+i)$ for $n=1,2,3,\ldots.$
The author \cite{harmonic} posed many conjectural series identities involving both binomial coefficients
and harmonic numbers.

Our first theorem confirms Conjecture~5.1(i) of \cite{SunII}.
The four identities below occur there as (5.1)--(5.4), respectively.

\begin{theorem}\label{thm:four}
We have
\begin{align}
 \sum_{k=1}^\infty\frac{10k-3}{(2k-1)k^2\,3^k C_k}
   &=\frac{L_2}2,\label{eq:51}\\
 \sum_{k=1}^\infty\frac{(4k-1)3^k}{(2k-1)k^2 C_k}
   &=2L_2,\label{eq:52}\\
 \sum_{k=1}^\infty\frac{(10k-3)A_k-12}{(2k-1)k^2\,3^k C_k}
   &=\frac{4\pi^3}{27\sqrt3},\label{eq:53}\\
 \sum_{k=1}^\infty\frac{3^k\left((4k-1)B_k+\frac{6k}{2k-1}\right)}
 {(2k-1)k^2 C_k}
   &=\frac{8\pi^3}{27\sqrt3},\label{eq:54}
\end{align}
where
\[
 \begin{aligned}
 A_k=3H_{3k-1}+4H_{2k-1}-6H_{k-1}\quad\text{and}\quad
 B_k=3H_{3k-1}-3H_{2k-1}-H_{k-1}.
 \end{aligned}
\]
\end{theorem}

\begin{remark}
Since $C_{k+1}/C_k\to27$ and $H_k=O(\log(k+1))$, all four
series converge absolutely. The author conjectured \eqref{eq:51}-\eqref{eq:54} on October 15, 2023.
 In \eqref{eq:51} the ratio of successive
terms tends to $1/81$. In June 2025 Lorenz Milla informed the
author that he had used this formula to compute the first $10^{12}$
decimal digits of $L_2$; J. Zuniga \cite[p.~8, (40)]{Zuniga} also reported
this computation and listed the formula as a conjecture due to the current author. 
\end{remark}

The values in \eqref{eq:53} and \eqref{eq:54} are related to the constant $L_3$.
The partial fraction expansion in \cite[Eq.~4.22.4]{DLMF} gives
$\sum_{m\in\Z}(m+x)^{-2}=\pi^2\csc^2(\pi x)$.
Thus, by locally uniform convergence away from the integer poles, we
may differentiate at $x=1/3$ to obtain
\begin{equation}\label{eq:L3}
 27L_3=\sum_{m\in\Z}\frac1{(m+1/3)^3}
 =\pi^3\cot(\pi/3)\csc^2(\pi/3)=\frac{4\pi^3}{3\sqrt3}.
\end{equation}

The two bases $1/3$ and $3$ in Theorem~\ref{thm:four} arise from
a single divisibility condition on polynomials in the evaluation of
a double integral. We use this to prove \eqref{eq:51} and \eqref{eq:52}
in Section~\ref{sec:triangle}. A second proof of \eqref{eq:52} in
Section~\ref{sec:wz} gives \eqref{eq:54} on taking one more derivative.
For \eqref{eq:53} we introduce a parameter in the integral for
\eqref{eq:51}. Its derivative leads to double sums at sixth roots of
unity, which we evaluate in Sections~\ref{sec:param} and~\ref{sec:sums}.

For an elegant introduction to Ramanujan-type series for $1/\pi$, one may consult S.~Cooper \cite[pp.~613--666]{Co}.
We now turn to a family of series for $1/\pi$ introduced by the author.
As in \cite{SunW}, for $n\in\N$ let
\begin{equation}\label{eq:W}
 \begin{aligned}
 W_n(x)&=\sum_{k=0}^n\binom nk\binom{n+k}k\binom{2k}k\binom{2(n-k)}{n-k}x^k\\
 &=\sum_{k=0}^n\binom{n+k}{2k}\binom{2k}k^2\binom{2(n-k)}{n-k}x^k.
 \end{aligned}
\end{equation}
Here we have used $\binom nk\binom{n+k}k=\binom{n+k}{2k}\binom{2k}k$.
In \cite[Conjecture~1.1]{SunW} the author proposed nine conjectural series
for $1/\pi$ involving $W_n(x)$. Van Hoeij, Tsai and Ye
\cite[Theorem~1.1, (1.15)--(1.22)]{HTY} proved the eight identities
(1.8)--(1.15) of \cite{SunW} by modular parametrizations.
Theorem~\ref{thm:W} gives (1.7) of \cite{SunW} and a companion
identity without the weight $4n+1$. We use the parameter convention
\[
 K(m)=\int_0^{\pi/2}\frac{\dd\theta}{\sqrt{1-m\sin^2\theta}}
 \qquad(0\le m<1).
\]

\begin{theorem}\label{thm:W}
We have
\begin{equation}
 \sum_{n=0}^\infty\frac{4n+1}{6^n}W_n\left(-\frac18\right)
 =\frac{\sqrt{72+42\sqrt3}}{\pi}\label{eq:Wt}
 \end{equation}
 and
 \begin{equation}
 \sum_{n=0}^\infty\frac1{6^n}W_n\left(-\frac18\right)
 =\frac4{\pi^2}K\left(\frac12\right)^2.\label{eq:Wu}
\end{equation}
Both series converge absolutely.
\end{theorem}

In Sections~\ref{sec:reduction} and~\ref{sec:reflection} we express
both series as integrals over $[\pi/6,\pi/3]$.
Reflection about $\pi/4$ pairs the parameters $m$ and $1-m$.
Expanding $K(m)+K(1-m)$ and $K(m)-K(1-m)$ separately reduces
the integrals to beta integrals. A cubic transformation then
gives both evaluations.

Our third theorem concerns two series for $1/\pi^2$ proposed by the
author in \cite[Conjecture~1.4, (1.22) and (1.23)]{S11}.
For $n\in\N$, write
\[
 \begin{aligned}
 b_n=\sum_{j=0}^n\binom{-1/4}{j}^{\!2}\binom{-3/4}{n-j}^{\!2}
 \ \text{and}\ 
 D(n)=\sum_{j=0}^n\binom nj^{\!2}\binom{2j}j\binom{2n-2j}{n-j}.
 \end{aligned}
\]
Note that $D(n)$ is the $n$th Domb number.

\pagebreak[3]
\begin{theorem}\label{thm:pi2}
We have
\begin{align}
 \sum_{n=0}^\infty\frac{18n^2+7n+1}{(-128)^n}\binom{2n}n^{\!2} b_n
 &=\frac{4\sqrt2}{\pi^2},\label{eq:pi2a}\\
 \sum_{n=0}^\infty\frac{40n^2+26n+5}{(-256)^n}\binom{2n}n^{\!2} D(n)
 &=\frac{24}{\pi^2}.\label{eq:pi2b}
\end{align}
The first series converges absolutely and the second converges
conditionally.
\end{theorem}
\begin{remark} Our \eqref{eq:pi2b} was originally motivated by the identities
\begin{equation*}\sum_{n=0}^\infty\frac{5n+1}{64^n}D(n)=\frac 8{\sqrt3\,\pi}
\ \ \text{and}\ \ \sum_{n=0}^\infty\frac{3n+1}{(-32)^n}D(n)=\frac2{\pi}\end{equation*}
obtained by H. H. Chan, S. H. Chan and Z. Liu \cite{CCL} and M. D. Rogers \cite{Rogers}, respectively.
\end{remark}

In Section~\ref{sec:pi2} we introduce a parameter in each sum and
use telescoping in two indices. For \eqref{eq:pi2a} the resulting
function is periodic, and a growth estimate makes it constant.
For \eqref{eq:pi2b} a beta integral controls the boundary terms.
A finite geometric sum recovers the series in its original order,
and a Gaussian integral gives its value.

\section{Two elementary evaluations}\label{sec:triangle}

For $0<z\le3$ and $A\in\R$, let
\[
 S(z,A)=\sum_{k=1}^\infty
 \frac{((3A-2)k+1-A)z^k}{(2k-1)k^2 C_k}
 \quad\text{and}\quad  R_z(t)=\frac{t^2}4\big(3-z+(1+z)t\big).
\]
We first reduce $S(1/3,4)$ and $S(3,2)$ to logarithmic integrals.

\begin{lemma}\label{lem:real}
Let $(z,A,c)=(1/3,4,1/4)$ or $(3,2,3/4)$. Then
\begin{equation}\label{eq:real}
 S(z,A)=-\frac{2z}{3c}\int_0^1
 \frac{\log R_z(t)}{(2+t)^2+zt^2}\dd t.
\end{equation}
\end{lemma}

\begin{proof}
Let $\Delta=\{(x,y): x,y>0,\ x+y<1\}$, $r=x+y$ and
$p=xy(1-r)$. Write $\Bfun(a,b)=\int_0^1 u^{a-1}(1-u)^{b-1}\dd u$
for $\Rea a,\Rea b>0$. We use
$\Bfun(a,b)=\Gamma(a)\Gamma(b)/\Gamma(a+b)$
\cite[Eq.~5.12.1]{DLMF}, where $\Gamma$ denotes the gamma function. Putting $x=ru$ and
$y=r(1-u)$, with Jacobian of absolute value $r$, we obtain
\begin{align*}
 \iint_\Delta p^{k-1}\dd x\dd y
 &=\Bfun(k,k)\Bfun(2k,k)=\frac3{k^2C_k},\\
 \iint_\Delta\frac{p^{k-1}}r\dd x\dd y
 &=\Bfun(k,k)\Bfun(2k-1,k)=\frac{3k-1}{2k-1}\cdot\frac3{k^2C_k}.
\end{align*}
As $0<p\le1/27$, we have $zp\le1/9$. The geometric expansion
can therefore be integrated term by term, with a majorant
proportional to $|A|/r+1$, which is integrable on $\Delta$. This gives
\begin{equation}\label{eq:triangle}
 S(z,A)=\frac z3\iint_\Delta\frac{A/r-1}{1-zp}\dd x\dd y.
\end{equation}
By symmetry, we may integrate over $x\ge y$ and double the result.
Putting $s=x-y$ cancels this factor of two by the Jacobian. Thus
\[
 S(z,A)=\frac z3\int_0^1\int_0^r
 \frac{A-r}{r(1-(1-r)(r^2-s^2)z/4)}\dd s\dd r.
\]

To integrate first with respect to $r$, put $q=s/(2+r)$. The
choice of $2$ makes the linear term of $(1-r)(2+r)^2$ vanish.
The new region is given by $0<q<1/3$ and $2q/(1-q)<r<1$. Write
\begin{align*}
 D&=1-\frac z4(1-r)\big(r^2-q^2(2+r)^2\big)
  =R_z(r)+(1+zq^2)\frac{(1-r)(2+r)^2}4.
\end{align*}
The inner integrand, apart from $z/3$, is $(A-r)(2+r)/(rD)$.
Direct differentiation gives
\begin{equation}\label{eq:logder}
 \frac{\partial}{\partial r}\log\frac{R_z(r)}D
 =\frac{(1+zq^2)(2+r)}{rD}\cdot
 \frac{3-z(1-r)^2}{3-z+(1+z)r}.
\end{equation}
The last quotient is a polynomial in $r$ precisely when its
numerator vanishes at $r=(z-3)/(1+z)$, i.e.,
\[
 3(1+z)^2-16z=(3z-1)(z-3)=0.
\]
For $z=1/3$ the quotient is $(4-r)/4$, and for $z=3$ it is
$3(2-r)/4$. Thus in either case it equals $c(A-r)$.
At $r=1$ we have $R_z(r)=D=1$, and at $r=2q/(1-q)$ we have $D=1$.
Therefore
\[
 S(z,A)=-\frac z{3c}\int_0^{1/3}
 \frac{\log R_z(2q/(1-q))}{1+zq^2}\dd q.
\]
The substitution $q=t/(2+t)$ gives \eqref{eq:real}. The singularity
at $t=0$ is logarithmic.
\end{proof}

\begin{proof}[Proof of \eqref{eq:51} and \eqref{eq:52}]
Let $P(t)=1+t+t^2$ and $Q(t)=1-t+t^2$. Expanding
$1/P(t)=(1-t)/(1-t^3)$ and integrating the nonnegative terms gives
\begin{equation}\label{eq:L2}
 L_2=-\int_0^1\frac{\log t}{P(t)}\dd t.
\end{equation}
Since $R_3(t)=t^3$ and $(2+t)^2+3t^2=4P(t)$,
Lemma~\ref{lem:real} gives $S(3,2)=2L_2$.
As $R_{1/3}(t)=t^2(t+2)/3$, the same lemma yields
\[
 S(1/3,4)=\frac23J,\qquad
 J=-\int_0^1\frac{\log(t^2(t+2)/3)}{P(1+t)}\dd t.
\]

For $a>0$, set
\[
 B(a)=-\int_0^a\frac{\log x}{Q(x)}\dd x.
\]
Since $Q(1/u)=Q(u)/u^2$, the substitution $x=1/u$ gives
\[
 \int_0^\infty\frac{\log x}{Q(x)}\dd x=0
\]
and
\[
 B(a)
     =-\int_0^{1/a}\frac{\log u}{Q(u)}\dd u=B\left(\frac 1a\right).
\]
Both improper integrals converge absolutely. As $Q(t+2)=P(1+t)$, we have
\[
 J+B(2)=-\int_0^1\frac{\log(t^2/3)}{P(1+t)}\dd t+B(3).
\]
 Put $x=t^2/3$ in $B(3)=B(1/3)$. As
\[
 \frac{2t}{3Q(t^2/3)}
 =\frac1{P(1-t)}-\frac1{P(1+t)},
\]
the terms with denominator $P(1+t)$ cancel. Replacing $t$ by $1-x$
now gives
\[
 J+B(2)=-\int_0^1\log\frac{(1-x)^2}3\,\frac{\dd x}{P(x)}.
\]
The involution $T(x)=(1-x)/(1+2x)$ interchanges $0$ and $1$. Note that
\[
 \frac{-T'(x)}{P(T(x))}=\frac1{P(x)}\quad\text{and}\quad
 \frac{(1-x)(1-T(x))}3=xT(x).
\]
Averaging the last integral with its transform under $T$, we find
\[
 J+B(2)=-\int_0^1\frac{\log x+\log T(x)}{P(x)}\dd x=2L_2.
\]

It remains to evaluate $B(2)$. Using $P(x)Q(x)=P(x^2)$ and then
putting $u=x^2$, we get
\[
 B(1)-L_2=-\int_0^1\frac{2x\log x}{P(x^2)}\dd x=\frac{L_2}2.
\]
Also, $B(2)=B(1/2)$ and $Q(1-x)=Q(x)$. Thus, with $u=x/(1-x)$, we have
\[
 2B(2)-B(1)=\int_0^{1/2}\frac{\log((1-x)/x)}{Q(x)}\dd x
 =-\int_0^1\frac{\log u}{P(u)}\dd u=L_2.
\]
Consequently, $B(2)=5L_2/4$, $J=3L_2/4$ and $S(1/3,4)=L_2/2$.
\end{proof}

\section{A differentiated Wilf--Zeilberger pair}\label{sec:wz}

A single telescoping identity gives both series with the factor
$3^k$ in the numerator. We use the method of Wilf and Zeilberger
\cite{WZ}. For $x\ge0$ and $n=1,2,\ldots$, define $F_n(x)$ and
$G_n(x)$ by
\begin{equation}\label{eq:pair}
 \begin{aligned}
 F_1(x)&=\frac1{3x+1}-\frac1{3x+2},\\
 \frac{F_{n+1}(x)}{F_n(x)}
 &=\frac{n+1}{2(2n-1)}\cdot
 \frac{(3x+2n-1)(3x+2n)}{(3x+3n+1)(3x+3n+2)},\\
 G_n(x)&=-\frac{3x(4n+3x-1)}{2n(2n-1)}F_n(x).
 \end{aligned}
\end{equation}
The choice of $F_n$ comes from Au's $\mathrm{Seed10}(a,d,x)$
\cite[p.~8, item~(13) of the preprint]{AuWZ}.
To see the normalization, put $a=2n-1$, $d=n+1/3+h$, and take
$(-1)^z=e^{\pi\ii z}$ in that seed. Write $[h]$ for the coefficient
of $h$ at zero. Then
\[
 [h]\,\mathrm{Seed10}(2n-1,n+1/3+h,x)
 =\frac{9\sqrt3}{2\pi}e^{2\pi\ii/3} F_n(x).
\]
Indeed, the only vanishing factor is
$1/\Gamma(-n+3h)=3(-1)^n n!\,h+O(h^2)$.
The gamma recurrence gives the quotient in \eqref{eq:pair}
for two successive coefficients, and the triplication formula at
$x+1/3$ gives the stated factor for $n=1$
\cite[Sec.~5.2(i) and Eq.~5.5.6]{DLMF}. We verify the telescoping
identity directly below.

\begin{lemma}\label{lem:wz}
For $j=1,2$ we have
\begin{equation}\label{eq:sumwz}
 \sum_{n=1}^\infty G_n^{(j)}(0)=(-3)^j j!\, L_{j+1}.
\end{equation}
\end{lemma}

\begin{proof}
Induction on $n$ gives
\[
 \frac{F_n(x+1)}{F_n(x)}
 =\frac{(3x+2n-1)(3x+2n)(3x+2n+1)}
 {(3x+3)(3x+3n+1)(3x+3n+2)}.
\]
Dividing by $F_n(x)$ and using this ratio and \eqref{eq:pair},
one verifies
\[
 F_{n+1}(x)-F_n(x)=G_n(x+1)-G_n(x).
\]
For fixed $n$ the rational function $G_n$ has a finite nonzero
limit at infinity. Its derivatives of positive order tend to zero.
Thus, differentiating $j$ times and summing at $x=0,\ldots,M$
before letting $M\to\infty$, we get
\[
 \sum_{m=0}^\infty\big(F_{n+1}^{(j)}(m)-F_n^{(j)}(m)\big)
 =-G_n^{(j)}(0).
\]

For $x\ge0$ the ratio $F_{n+1}(x)/F_n(x)$ is at most $1$ for
$n=1$ and at most $1/2$ for $n\ge2$. The first and second
derivatives of its logarithm are uniformly $O(1/n)$ and
$O(1/n^2)$, respectively, by \eqref{eq:pair}. The corresponding
derivatives of $\log F_1(x)$ are bounded. Hence
\[
 |F_n^{(j)}(x)|\ll 2^{-n}(1+\log^j n)F_1(x)\qquad(j=1,2).
\]
In particular, $\sum_{n\ge1}\sum_{m\ge0}|F_n^{(j)}(m)|<\infty$,
since $\sum_{m\ge0}F_1(m)<\infty$. The differentiated relation
then gives an absolutely convergent series in $G_n^{(j)}(0)$.
For $N\ge1$, telescoping in $n$ yields
\[
 \sum_{n=1}^N G_n^{(j)}(0)
 =\sum_{m\ge0}\big(F_1^{(j)}(m)-F_{N+1}^{(j)}(m)\big).
\]
The bound above shows that the remainder tends to zero as
$N\to\infty$. The definition of $F_1$ yields \eqref{eq:sumwz}.
\end{proof}

\begin{proof}[Proof of \eqref{eq:52} and \eqref{eq:54}]
At $x=0$ the ratio in \eqref{eq:pair} is
$n(n+1)/((3n+1)(3n+2))$. It follows that $F_n(0)=3^n/(n C_n)$.
Logarithmic differentiation of the product for $F_n$ gives
\begin{align*}
 \frac{F_n'(0)}{F_n(0)}
 &=3H_{2n-2}-3\sum_{\substack{1\le j\le3n\\3\nmid j}}\frac1j\\
 &=3H_{2n-2}-3H_{3n}+H_n=-B_n-\frac3{2n-1}.
\end{align*}
Consequently,
\begin{align*}
 G_n'(0)&=-\frac32\,\frac{(4n-1)3^n}{(2n-1)n^2 C_n},\\
 G_n''(0)&=\frac{3\cdot3^n}{(2n-1)n^2 C_n}
 \left((4n-1)B_n+\frac{6n}{2n-1}\right),
\end{align*}
where $3(4n-1)/(2n-1)-3=6n/(2n-1)$. By Lemma~\ref{lem:wz}
the two sums in question are $2L_2$ and $6L_3$, respectively.
\end{proof}

\section{A parameter integral for the harmonic sum}\label{sec:param}

Let $\Sigma$ denote the left-hand side of \eqref{eq:53}. To produce
$A_k$ we vary the two beta factors in the integral for $S(1/3,4)$.
Indeed, in \eqref{eq:triangle} take $x=ru$, $y=r(1-u)$ and put
\[
 y_r=\frac{r^2(1-r)}{12}=\sin^2\theta\ \ \text{with}\ \
 \theta=\theta(r)\in(0,\pi/2)\quad(0<r<1).
\]
The inner integral is
\[
 \int_0^1\frac{\dd u}{1-4y_r u(1-u)}
 =\frac{\theta}{\sin\theta\cos\theta},
\]
as one sees by putting $v=2u-1$.

For real $|h|<1/8$ and $y=\sin^2\theta$ with $0<\theta<\pi/2$,
define
\begin{align}
 U_h(y)&=\frac{(\sin\theta)^{4h}(\cos\theta)^{-2h}}
                 {\sin\theta\cos\theta}
 \int_0^\theta(\sin\phi)^{-4h}(\cos\phi)^{2h}\dd\phi,
 \label{eq:Uh}\\
 I(h)&=\frac19\int_0^1(4-r)(1-r)^{-3h}U_h(y_r)\dd r.
 \label{eq:Ih}
\end{align}

\begin{lemma}\label{lem:dI}
We have $I(0)=S(1/3,4)$ and $I'(0)=\Sigma$.
\end{lemma}

\begin{proof}
The first assertion follows from the preceding integral. With
$v=\sin^2\phi$ in \eqref{eq:Uh} we have
\[
 U_h(y)=\frac12 y^{2h-1/2}(1-y)^{-h-1/2}
 \int_0^y v^{-2h-1/2}(1-v)^{h-1/2}\dd v.
\]
Putting $v=yt$ gives
\[
 U_h(y)=\frac12(1-y)^{-h-1/2}
 \int_0^1 t^{-2h-1/2}(1-yt)^{h-1/2}\dd t.
\]
The binomial expansions converge uniformly on each closed disk
$|y|\le R<1$, with $t^{-2h-1/2}$ integrable on $(0,1)$. This
gives an analytic extension of $U_h$ to the unit disk.
Differentiating the expression with upper limit $y$, we obtain
\[
 y(1-y)U_h'(y)+\big(\tfrac12-2h-(1-h)y\big)U_h(y)=\frac12.
\]
Thus $U_h(y)=\sum_{m\ge0}c_m(h)y^m$ for $|y|<1$, where
\[
 c_0(h)=\frac1{1-4h}\quad\text{and}\quad
 \frac{c_m(h)}{c_{m-1}(h)}=\frac{m-h}{m+1/2-2h}\quad(m\ge1).
\]
We have $0<c_m(h)\le2$ and, by logarithmic differentiation,
$|c_m'(h)|\ll1+\log(m+1)$. As $0\le y_r\le1/81$,
both the expansion and its derivative with respect to $h$ may
be integrated term by term in \eqref{eq:Ih}. An integrable
majorant is a constant times
$(1-r)^{-3/8}(1+|\log(1-r)|)$.

Combining $4\Bfun(2k-1,k-3h)-\Bfun(2k,k-3h)$ into one beta
factor gives
\begin{equation}\label{eq:beta}
 I(h)=\sum_{k=1}^\infty
 \frac{c_{k-1}(h)\Bfun(2k,k-3h)}{9\cdot12^{k-1}}\,
 \frac{10k-3-12h}{2k-1}.
\end{equation}
At $h=0$ we have $c_{k-1}(0)=\Bfun(1/2,k)/2$ and hence
\[
 \frac{c_{k-1}(0)\Bfun(2k,k)}{9\cdot12^{k-1}}
 =\frac1{3^k k^2 C_k}.
\]
The two logarithmic derivatives are
\begin{gather*}
 \frac{c_{k-1}'(0)}{c_{k-1}(0)}
 =4-H_{k-1}+2\sum_{j=1}^{k-1}\frac1{j+1/2}
 =4H_{2k-1}-3H_{k-1},\\
 \left.\frac{\partial}{\partial h}\log\Bfun(2k,k-3h)\right|_{h=0}
 =3\sum_{j=k}^{3k-1}\frac1j=3H_{3k-1}-3H_{k-1},
\end{gather*}
where the last line follows from
$\Bfun(2k,k-3h)=(2k-1)!/\prod_{j=k}^{3k-1}(j-3h)$.
Their sum is $A_k$, and differentiation of the remaining numerator
in \eqref{eq:beta} gives $-12$. This proves $I'(0)=\Sigma$.
\end{proof}

\begin{lemma}\label{lem:trig}
Put $\alpha=\pi/3$ and $\ell(x)=\log(2\sin(x/2))$ for
$0<x<2\pi$. Then
\begin{equation}\label{eq:trig}
 \frac{\Sigma}4=\int_0^\alpha\frac{\dd x}{1+2\cos x}
 \int_x^\alpha\big(\ell(3x)-3\ell(x)-\ell(3y)\big)\dd y.
\end{equation}
\end{lemma}

\begin{proof}
Write $D=\cos\theta(r)$ and $u=(2+r)\sqrt{1-r}/(2D)$.
From $D^2=1-r^2(1-r)/12$ we get
\[
 1-u^2=\frac{r^2(2+r)}{3D^2},\qquad
 \frac{-u'(r)}{1-u^2}=\frac{4-r}{4r\sqrt{1-r}\,D},\qquad
 \frac{1-u^2}{8u}=\frac{y_r}{D(1-r)^{3/2}}.
\]
Thus $u$ decreases from $1$ to $0$. Writing $r=r(u)$ for the
inverse, we deduce from \eqref{eq:Uh} and \eqref{eq:Ih} that
\[
 I(h)=\frac8{3\sqrt3}\int_0^1\int_0^{\theta(r(u))}
 \left(\frac{(1-u^2)\cos\phi}{8u\sin^2\phi}\right)^{2h}
 \dd\phi\,\frac{\dd u}{1-u^2}.
\]
Set $X=u\cos\phi$ and $Y=\sin\phi$. The Jacobian is $\cos^2\phi$,
so that, with $\Omega$ denoting the image of the region of integration,
\begin{equation}\label{eq:XY}
 I(h)=\frac8{3\sqrt3}\iint_\Omega
 \left(\frac{1-X^2-Y^2}{8XY^2}\right)^{2h}
 \frac{\dd X\dd Y}{1-X^2-Y^2}.
\end{equation}
The inverse is $\phi=\arcsin Y$, $u=X/\sqrt{1-Y^2}$.
Since $0\le Y\le1/9$, the map and its inverse extend continuously
to the closures of the regions. The lower boundary of $\Omega$
is the segment $0\le X\le1$ and $Y=0$, and the upper boundary
$\phi=\theta(r)$ is given by
\[
 X=\frac{(2+r)\sqrt{1-r}}2\quad\text{and}\quad
 Y=\frac{r\sqrt{1-r}}{2\sqrt3}.
\]
Here $X$ decreases strictly from $1$ to $0$. For fixed $0<X<1$, membership in $\Omega$ is equivalent to
$0<Y<\sqrt{1-X^2}$ and
\[
 Y<\sin\theta\big(r(X/\sqrt{1-Y^2})\big).
\]
The right side minus the left side is positive at $Y=0$ and
negative at $Y=\sqrt{1-X^2}$, by continuity. It vanishes only
once by strict monotonicity of $X$ on the upper boundary.
Thus each vertical slice is precisely the interval below that
boundary and above the real axis. On the upper boundary put
$\sqrt{1-r}=2\sin\psi$. The triple-angle formulas give
$X=\sin3\psi$ and $Y=\cos3\psi\tan\psi/\sqrt3$. Hence the whole
region $\Omega$ is parametrized once by
\[
 X=\sin3\psi,\qquad Y=\frac{\cos3\psi\tan v}{\sqrt3},
 \qquad 0<v<\psi<\frac{\pi}6.
\]
The absolute Jacobian is $\sqrt3\cos^2(3\psi)\sec^2 v$, and
$1-X^2-Y^2=\cos^2(3\psi)(1-\tan^2 v/3)$. Therefore
\[
 I(h)=8\int_0^{\pi/6}\int_v^{\pi/6}
 \frac{\sin v}{\sin3v}
 \left(\frac{\sin3v}{8\sin^3 v\sin3\psi}\right)^{2h}
 \dd\psi\dd v.
\]
If $T$ denotes the positive quantity raised to the power $2h$,
then $T^{2h}|\log T|\ll T^{1/5}+T^{-1/5}$ for $|h|\le1/20$.
The majorant is integrable with respect to the displayed measure
since $I(\pm1/10)$ are finite. Differentiate at $h=0$ and put
$x=2v$, $y=2\psi$. As $\sin3v/\sin v=1+2\cos x$, the result
follows from Lemma~\ref{lem:dI}.
\end{proof}

\section{Double sums at sixth roots of unity}\label{sec:sums}

In this section let $\xi=e^{\ii\pi/3}$ and read the integer
subscripts $a,b$ modulo $6$. We omit the comma for single-digit
subscripts. Define
\[
 Y_{ab}=\frac1{\sqrt3}\Ima\sum_{m>n\ge1}
 \frac{\xi^{am+(b-a)n}}{m^2n}\quad\text{and}\quad
 X_{ab}=\frac1{\sqrt3}\Ima\sum_{m>n\ge1}
 \frac{\xi^{am+(b-a)n}}{mn^2}.
\]
Here $Y_{ab}$ is defined for all $a,b$, and $X_{ab}$ only for
$a\ne0$. The sum defining $Y_{ab}$ converges absolutely. For $X_{ab}$
we sum in order of increasing $m$. Since
\[
 \sum_{1\le n<m}\frac{\xi^{(b-a)n}}{n^2}
 =\sum_{n=1}^\infty\frac{\xi^{(b-a)n}}{n^2}+O(1/m),
\]
Dirichlet's test gives convergence. In particular,
$Y_{-a,-b}=-Y_{ab}$ by conjugation.

We write $\Li_s(z)=\sum_{j=1}^\infty z^j/j^s$ for $s=1,2,3$
where the series converges. In particular, $\Li_1(z)=-\log(1-z)$.
The logarithms $\log(1-\xi^j z)$ are defined by their power series
in the open unit disk and by continuity at regular boundary points.

\begin{lemma}\label{lem:arc}
For the sum $\Sigma$ in Lemma~\ref{lem:trig}, we have
\begin{equation}\label{eq:arc}
 \begin{aligned}
 \frac{\Sigma}4&=Z-\frac9{16}L_3\ \text{with}\
 Z=2Y_{02}+2Y_{22}-2Y_{24}-4Y_{31}-Y_{11}-2Y_{15}+6Y_{20}.
 \end{aligned}
\end{equation}
\end{lemma}

\begin{proof}
With $P(z)=1+z+z^2$ and $\omega=\xi^2$, let
\begin{align*}
 b(z)&=\log(1-z^3),\qquad \Phi(z)=b(z)-3\log(1-z),\\
 H(z)&=\int_0^z\frac{\dd w}{P(w)}
 =\frac{\ii}{\sqrt3}\big(\log(1-\omega z)-\log(1-\omega^2z)\big),\\
 g(z)&=\int_z^\xi b(w)\frac{\dd w}w
 =\frac{\Li_2(z^3)-\Li_2(-1)}3.
\end{align*}
On the arc $z=e^{\ii x}$, $0<x\le\alpha=\pi/3$, take
$\log(z/\xi)=\ii(x-\alpha)$. Then
$\dd H(z)=\ii\dd x/(1+2\cos x)$ and
$g(e^{\ii x})=\ii\int_x^\alpha b(e^{\ii y})\dd y$.
For $0<x<\alpha$ we have $\Rea b(e^{\ii x})=\ell(3x)$ and
$\Rea\log(1-e^{\ii x})=\ell(x)$. Hence \eqref{eq:trig} gives
\[
 \frac{\Sigma}4=\Rea\int_1^\xi\big(\log(z/\xi)\Phi(z)+g(z)\big)\dd H(z).
\]
Now $g(\xi)=0$, $g(1)=\pi^2/12$ and $H(1)=\pi/(3\sqrt3)$.
By integration by parts and \eqref{eq:L3},
\begin{equation}\label{eq:contour}
 \frac{\Sigma}4=-\frac9{16}L_3+
 \Rea\int_1^\xi\left(\log(z/\xi)\Phi(z)\dd H(z)
             +H(z)b(z)\frac{\dd z}z\right).
\end{equation}
The differential in parentheses is holomorphic in the open sector
$0<|z|<1$, $0<\arg z<\alpha$, with $\log(z/\xi)=\log z-\ii\alpha$.
Its coefficient extends analytically across the arc away from
$1$ and has bounds $O(1+|\log|1-z||)$ at $1$ and
$O(|z|(1+|\log|z||))$ at $0$, uniformly within the sector.
Consequently integrals over small circular arcs at $1$ and $0$
tend to zero. Cauchy's theorem allows us to replace the arc
by the two radii from $1$ to $0$ and from $0$ to $\xi$.

Put $l_a(t)=\log(1-\xi^at)$ for $0<t<1$. We shall use
\begin{equation}\label{eq:dl}
 \frac1{\sqrt3}\Ima\int_0^1\log t\,l_a(t)\dd l_b(t)=-Y_{ba}.
\end{equation}
Indeed, expand $l_a(t)$ and $l_b'(t)$ in powers of $t$ and use
$\int_0^1t^{m-1}\log t\dd t=-1/m^2$.
The sum of the integrals of the absolute values is bounded by
$\sum_{m\ge1}H_{m-1}/m^2<\infty$.

For $d=0,1$ let $J_d$ be the real part of the integral in
\eqref{eq:contour} along the radius from $0$ to $\xi^d$. Along
$z=\xi^d t$, put
\[
 b_d=l_d+l_{d+2}+l_{d+4}\quad\text{and}\quad  T_d=l_{d+2}-l_{d+4}.
\]
Then $b(z)=b_d$, $\Phi(z)=b_d-3l_d$ and
$H(z)=\ii T_d/\sqrt3$. On the real radius $\Phi(z)\dd H(z)$
is real, so that the constant $-\ii\alpha$ in $\log(z/\xi)$
does not contribute to $J_0$. Integrating $T_d b_d\dd t/t$
by parts, we get
\begin{align*}
 J_d&=-\Rea\frac{\ii}{\sqrt3}\int_0^1\log t\,
 \big(3l_d\dd T_d+T_d\dd b_d\big)\\
 &=-3(Y_{d+2,d}-Y_{d+4,d})
 -\sum_{j\in\{d,d+2,d+4\}}(Y_{j,d+2}-Y_{j,d+4}),
\end{align*}
where the boundary term $\log t\,T_d b_d$ vanishes at both ends
and the last equality follows from \eqref{eq:dl}. More explicitly, conjugation gives
\begin{align*}
 J_0&=-6Y_{20}-2Y_{02}-2Y_{22}+2Y_{24},\\
 J_1&=-4Y_{31}-Y_{11}-2Y_{15}.
\end{align*}
The orientation of the two radii gives $J_1-J_0=Z$, proving
\eqref{eq:arc}.
\end{proof}

We next derive the relations needed to evaluate $Z$.
For the general theory of products and distribution relations at
roots of unity see Zhao \cite{Zhao}. For changes of variable in
iterated integrals see also Au \cite{AuInt}. Put
\[
 P_{ab}=\frac{\Ima(\Li_1(\xi^a)\Li_2(\xi^b))}{\sqrt3}\quad(a\ne0),
 \quad\text{and}\quad   V_b=\frac{\Ima\Li_3(\xi^b)}{\sqrt3}.
\]

\begin{lemma}\label{lem:shuffle}
For $a\ne0$ we have
\begin{gather}
 X_{ab}=P_{a,b-a}-Y_{b-a,b}-V_b,\label{eq:stuf}\\
 E_{ab}:=Y_{ab}+Y_{ba}-Y_{b-a,b}
          +P_{a,b-a}-P_{ab}-V_b=0.\label{eq:shuf}
\end{gather}
Also,
\begin{equation}\label{eq:dist}
 D_0:=Y_{01}+Y_{04}+Y_{31}+Y_{34}-\frac12 Y_{02}=0.
\end{equation}
\end{lemma}

\begin{proof}
Split the product $\Li_1(\xi^a)\Li_2(\xi^{b-a})$ according as
the first index is greater than, less than or equal to the second.
Truncating both series at the same upper limit and then passing to
the limit yields \eqref{eq:stuf}.
For $\Li_1(\xi^a)\Li_2(\xi^b)$ group the terms by $m+n$ and use
\[
 \frac1{mn^2}=\frac1{(m+n)n^2}+\frac1{(m+n)^2n}+\frac1{(m+n)^2m}.
\]
This yields $P_{ab}=X_{ab}+Y_{ab}+Y_{ba}$. To justify the grouping,
insert a factor $t^{m+n}$ with $0<t<1$ and then let $t$ tend to $1$
by Abel's theorem. Elimination of $X_{ab}$ gives \eqref{eq:shuf}.
Finally, summing $Y_{a+3i,b+3j}$ over $i,j=0,1$ selects even
$m-n$ and even $n$. The result is $Y_{2a,2b}/2$, which gives
\eqref{eq:dist} for $(a,b)=(0,1)$.
\end{proof}

\begin{lemma}\label{lem:mobius}
We have
\begin{align}
 M_0&:=Y_{10}-Y_{12}+Y_{40}-Y_{42}-Y_{20}+Y_{22}=0,
 \label{eq:mob1}\\
 N_0&:=X_{10}-X_{12}+Y_{04}-Y_{24}-Y_{02}+Y_{22}=0.
 \label{eq:mob2}
\end{align}
\end{lemma}

\begin{proof}
Consider the differential forms
\[
 \eta=\frac{\dd t}t,\qquad w_j=\frac{\xi^j\dd t}{1-\xi^j t},
 \qquad E=w_0-w_2.
\]
For three such forms write
\[
 [a,b,c]=\frac1{\sqrt3}\Ima\int_{0<t_3<t_2<t_1<1}
 a(t_1)b(t_2)c(t_3).
\]
These improper integrals converge absolutely for the words below.
The absolute inner integral of $w_j$ up to $t$ is $O(t)$ at $0$
and $O(1+|\log(1-t)|)$ at $1$. A middle $w_i$ increases the
latter bound at most to $O(1+|\log(1-t)|^2)$, which is integrable
against the outer $\eta$. With middle form $\eta$, the second
absolute integral is bounded at $1$, and the outer $w_i$ is
regular there for $i\ne0$. At $0$ the vanishing of the inner
integral cancels any pole of $\eta$. Expanding and integrating
successively gives
\[
 [\eta,w_i,w_j]=Y_{ij}\quad(\text{all }i,j)\quad\text{and}\quad
 [w_i,\eta,w_j]=X_{ij}\quad(i\ne0).
\]
For an upper limit $s<1$, each summand on the right acquires
a factor $s^m$. Now let $s\uparrow1$ and apply Abel's theorem.

The involution $f(t)=(1-t)/(1-\xi^2t)$ interchanges $0$ and $1$.
By differentiation,
\[
 f^*\eta=-E,\qquad f^*E=-\eta,\qquad f^*w_1=w_4-w_2.
\]
We may integrate the two words $(\eta,w_1,E)$ and $(w_1,\eta,E)$
along the reverse of $f([0,1])$ in place of $[0,1]$.
Indeed, $|f(t)|^2=(1-t)^2/(1+t+t^2)<1$ for $0<t<1$.
To justify path independence, consider the primitive
\[
 e(z)=\int_0^z E=-\log(1-z)+\log(1-\xi^2z).
\]
It is $O(z)$ at zero. Near $1$, both possible coefficients of
the middle form ($\eta$ or $w_1$) are holomorphic. If $h$ is
holomorphic near $1$, a primitive of $h(z)\log(1-z)$ can be
written locally as $A(z)\log(1-z)+B(z)$, where $A'=h$,
$A(1)=0$, and $B'=A/(1-z)$ is holomorphic at $1$. Thus the
second primitive extends continuously to $1$ from within the
disk and vanishes to at least first order at zero. The outermost
integrand has a removable singularity at zero and is continuous
at $1$. Its primitive therefore has a common endpoint limit.

The integrals also converge absolutely along $f([0,1])$ in reverse. The parametrization $f(1-t)$ has nonzero derivatives at
both endpoints, so distances to the endpoints are comparable
to $t$ and $1-t$, respectively. The preceding absolute integral
bounds apply also on this path, with $E$ in place of $w_j$.
These facts justify both the change of path by successive
integration in the disk and the subsequent reversal of the path.

Reversing a path reverses the three forms and introduces a minus
sign, as follows by reversing the three integration variables. We
therefore have
\[
 [\eta,w_1,E]=-[\eta,w_4-w_2,E]\quad\text{and}\quad
 [w_1,\eta,E]=-[\eta,E,w_4-w_2].
\]
Expanding $E$ gives \eqref{eq:mob1} and \eqref{eq:mob2}.
\end{proof}

\begin{proof}[Proof of \eqref{eq:53}]
We give the elimination explicitly. For $0\le b\le5$ put
\[
 u_b=\frac{\Ima\Li_2(\xi^b)}{\sqrt3 L_2},\quad
 v_b=\frac{\Rea\Li_2(\xi^b)}{\pi^2},\quad
 w_b^*=\frac{V_b}{L_3}.
\]
The values needed below are
\[
 \renewcommand{\arraystretch}{1.25}
 \begin{array}{c|rrrrrr}
 b&0&1&2&3&4&5\\ \hline
 u_b&0&3/4&1/2&0&-1/2&-3/4\\
 v_b&1/6&1/36&-1/18&-1/12&-1/18&1/36\\
 w_b^*&0&5/8&1/2&0&-1/2&-5/8
 \end{array}
\]
Indeed, $\Ima\Li_s(\xi^2)=\sqrt3 L_s/2$ for $s=2,3$ by grouping
indices modulo $3$. Summing $\Li_2$ over the three cube roots of
unity gives $\Li_2(1)/3$, where $\Li_2(1)=\pi^2/6$. These facts,
conjugation and
$\Li_s(z)+\Li_s(-z)=2^{1-s}\Li_s(z^2)$ for $|z|=1$, $s=2,3$,
give the table. For $a=1,2$, clearly
\[
 \Li_1(\xi^a)=-\log|1-\xi^a|+\frac{(3-a)\pi}6\ii.
\]
Consequently, by \eqref{eq:L3} we have
\begin{equation}\label{eq:Pab}
 P_{ab}=-\log|1-\xi^a|\,L_2 u_b
       +\frac{27(3-a)}8 L_3 v_b.
\end{equation}

With the notation of Lemmas~\ref{lem:arc}--\ref{lem:mobius},
we claim that
\begin{equation}\label{eq:elim}
 \begin{aligned}
 2Z-\frac{21}8L_3
 &=3E_{10}-E_{11}+4E_{12}-4E_{13}\\
 &\quad+E_{20}-4E_{21}+5E_{22}-4E_{23}\\
 &\quad-4D_0-5M_0-N_0.
 \end{aligned}
\end{equation}
To check this, substitute \eqref{eq:stuf} in $N_0$ and use
$Y_{-a,-b}=-Y_{ab}$. The terms in $Y$ on the right are
\[
 4Y_{02}+4Y_{22}-4Y_{24}-8Y_{31}-2Y_{11}-4Y_{15}+12Y_{20}.
\]
As $V_0=V_3=0$, we are left with $5V_1-10V_2$ and
$\sum_{a=1}^2\sum_{b=0}^5 c_{ab}P_{ab}$, where
\[
 (c_{ab})=\begin{pmatrix}
 -4&6&-8&4&0&2\\
 4&0&-5&4&1&-4
 \end{pmatrix}.
\]
In \eqref{eq:Pab} the logarithmic terms vanish since
$|1-\xi|=1$ and $\sum_b c_{2b}u_b=0$.
As $\sum_b c_{1b}v_b=-1/3$ and $\sum_b c_{2b}v_b=4/9$,
the terms in $P_{ab}$ contribute $-3L_3/4$. Together with
$5V_1-10V_2=-15L_3/8$ this proves \eqref{eq:elim}.

By Lemmas~\ref{lem:shuffle} and~\ref{lem:mobius} the right-hand
side of \eqref{eq:elim} is zero. Thus $Z=21L_3/16$, and
\eqref{eq:arc} yields
\[
 \Sigma=4\left(\frac{21}{16}-\frac9{16}\right)L_3
   =3L_3=\frac{4\pi^3}{27\sqrt3}.
\]
This completes the proof of Theorem~\ref{thm:four}.
\end{proof}

\section{Reduction to elliptic integrals}\label{sec:reduction}

The product formula for $\sum_{n\ge0}W_n(x)t^n$ in
\cite[Eq.~(2.5)]{HTY} holds near $t=0$. Its prefactor
$(1-4t+16tx)^{-1/2}$ is singular at $(t,x)=(1/6,-1/8)$.
The following integral shows that the generating function itself
is holomorphic there as a function of $t$ for $x=-1/8$.

In this section and Section~\ref{sec:reflection}, put $r=\sqrt3$. We use $K(m)$ as in
Section~1, and set
\[
 E(m)=\int_0^{\pi/2}\sqrt{1-m\sin^2\theta}\dd\theta
 \qquad(0\le m<1).
\]
Write $K_0=K(1/2)$ and $G_0=2E(1/2)-K_0$. The differentiation
formula for $K$ and Legendre's relation give
\begin{equation}\label{eq:legendre}
 K'(m)=\frac{E(m)-(1-m)K(m)}{2m(1-m)},\quad
 K'(1/2)=G_0,\quad K_0G_0=\frac\pi2.
\end{equation}
The first identity holds for $0<m<1$. Here and below a prime
denotes differentiation in the displayed argument. In
\cite[Eqs.~19.4.1 and 19.7.1]{DLMF} the modulus is $\sqrt m$,
and primes on elliptic integrals in the latter formula indicate
complementary integrals. Thus at $m=1/2$ that formula reads
$2K_0E(1/2)-K_0^2=\pi/2$.

\begin{lemma}\label{lem:generating}
For $|z|<1/4$, we have
\begin{equation}\label{eq:F}
 \begin{aligned}
 F(z)&:=\sum_{n=0}^\infty W_n\left(-\frac18\right)z^n
 =\frac4{\pi^2}\int_0^{\pi/2}\int_0^{\pi/2}
 \frac{\dd\alpha\dd\beta}
 {\sqrt{(1-4z\sin^2\beta)^2+2z\sin^2\alpha}},
 \end{aligned}
\end{equation}
where the square root is $1$ at $z=0$.
\end{lemma}

\begin{proof}
Set $u=\sin^2\alpha$, $v=\sin^2\beta$ and
$D(z)=(1-4vz)^2+2uz$. Expanding
$(1-4vz)^{-1}(1+2uz/(1-4vz)^2)^{-1/2}$ as a formal power
series gives
\[
 D(z)^{-1/2}=\sum_{k\ge0}\binom{2k}k
 \left(-\frac{uz}2\right)^k(1-4vz)^{-2k-1}.
\]
Its coefficient of $z^n$ is
\[
 \sum_{k=0}^n\binom{2k}k\binom{n+k}{2k}
 \left(-\frac u2\right)^k(4v)^{n-k}.
\]
Since $(2/\pi)\int_0^{\pi/2}\sin^{2j}\theta\dd\theta
=4^{-j}\binom{2j}j$, the mean of this coefficient over the
square $[0,\pi/2]^2$ is $W_n(-1/8)$ by \eqref{eq:W}.

We check uniform convergence of the Taylor series before integrating.
Write $D(z)=(1-\lambda_+z)(1-\lambda_-z)$, where
\[
 \lambda_\pm=4v-u\pm\sqrt{u(u-8v)}.
\]
If $u\le8v$, both absolute values are $4v$. If $u>8v$, both
are at most $u-4v+\sqrt{u(u-8v)}\le2u$. Thus
$|\lambda_\pm|\le4$ in all cases. The two binomial expansions
of $(1-\lambda_\pm z)^{-1/2}$ show that the coefficient of $z^n$
in $D(z)^{-1/2}$ has absolute value at most the coefficient $4^n$
in $(1-4z)^{-1}$. In particular, $|W_n(-1/8)|\le4^n$. For $0<R<1/4$, the
majorants $\sum_{n\ge0}(4R)^n$ and $\sum_{n\ge1}n4^nR^{n-1}$
for the series and its derivative are independent of $u,v$.
This proves \eqref{eq:F} and justifies differentiation under
the double integral at $z=1/6$.
\end{proof}

For $\pi/6<\phi<\pi/3$, let
\[
 \mathrm{d}\mu(\phi)=\frac{\dd\phi}
 {\sqrt{\sin(\phi-\pi/6)\sin(\pi/3-\phi)}}.
\]
The endpoint singularities are integrable. Define
\begin{equation}\label{eq:I01}
 \begin{aligned}
 I_0&=\int_{\pi/6}^{\pi/3} K(\sin^2\phi)\dd\mu(\phi),\\
 I_1&=\int_{\pi/6}^{\pi/3}
 \big(2(2r\tan\phi-1)E(\sin^2\phi)-K(\sin^2\phi)\big)\dd\mu(\phi).
 \end{aligned}
\end{equation}

\begin{lemma}\label{lem:reduction}
Let $S_0$ and $S_1$ be the left-hand sides of \eqref{eq:Wu} and
\eqref{eq:Wt}, respectively. Then
\begin{equation}\label{eq:S01}
 S_j=\frac{3^{3/4}}{\pi^2}I_j\qquad(j=0,1).
\end{equation}
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:generating}, $S_0=F(1/6)$ and
$S_1=F(1/6)+(2/3)F'(1/6)$. Put
\[
 A=1-\frac23\sin^2\beta,\qquad B=A^2+\frac13,\qquad
 m=\frac1{3B},\qquad D=A^2+\frac13\sin^2\alpha.
\]
In \eqref{eq:F} the integrand at $z=1/6$ is $D^{-1/2}$.
Applying $1+4z\,d/dz$ before setting $z=1/6$ changes it to
\[
 \frac{A(4-3A)-\frac13\sin^2\alpha}{D^{3/2}}
 =\frac{2A(2-A)}{D^{3/2}}-\frac1{\sqrt D}.
\]
Replacing $\alpha$ by $\pi/2-\alpha$, we get
\[
 \int_0^{\pi/2}\frac{\dd\alpha}{\sqrt D}=\frac{K(m)}{\sqrt B},\qquad
 \int_0^{\pi/2}\frac{\dd\alpha}{D^{3/2}}=\frac{E(m)}{A^2\sqrt B}.
\]
For the second identity use $K(m)+2mK'(m)=E(m)/(1-m)$,
which follows from \eqref{eq:legendre}.

Now set $\tan\phi=1/(rA)$. As $\beta$ increases from $0$ to
$\pi/2$, $\phi$ increases from $\pi/6$ to $\pi/3$. We have
\[
 m=\sin^2\phi,\qquad \frac{2-A}A=2r\tan\phi-1,\qquad
 \frac{d\phi}{d\beta}=\frac{2r\sin2\beta}{3(1+3A^2)}.
\]
Moreover,
\begin{align*}
 \sin(\phi-\pi/6)\sin(\pi/3-\phi)
 &=\frac{\sin2\phi-r/2}2\\
 &=\frac{r(1-A)(3A-1)}{4(1+3A^2)}
 =\frac{r\sin^2 2\beta}{12(1+3A^2)}.
\end{align*}
It follows that $\dd\beta/\sqrt B=(3^{3/4}/4)\dd\mu(\phi)$,
which gives \eqref{eq:S01}.
\end{proof}

\section{Evaluation of the elliptic integrals}\label{sec:reflection}

\subsection{Reflection and beta integrals}
In \eqref{eq:I01} reflect the upper half of the interval by
$\phi\mapsto\pi/2-\phi$. This leaves the measure unchanged and
replaces $\sin^2\phi$ by $1-\sin^2\phi$. On the lower half put
\[
 w=\cos2\phi,\qquad y=\sin2\phi,\qquad
 x=\frac{1-y}{1+y},\qquad \rho=\frac{2-r}{2+r}=(2-r)^2.
\]
Then $x$ decreases from $\rho$ to $0$, and
\begin{equation}\label{eq:x}
 w=\frac{2\sqrt x}{1+x},\qquad y=\frac{1-x}{1+x},\qquad
 \frac{d}{dw}=\frac{\sqrt x(1+x)}y\frac{d}{dx}.
\end{equation}
Since $\sin(\phi-\pi/6)\sin(\pi/3-\phi)=(y-r/2)/2$,
the change of variable, with the limits reversed, gives
\begin{equation}\label{eq:measure}
 \int_{\pi/6}^{\pi/4} h(\phi)\dd\mu(\phi)
 =\frac1{\sqrt{2+r}}\int_0^\rho
 \frac{h(\phi(x))}{\sqrt{x(\rho-x)(1+x)}}\dd x
\end{equation}
for any continuous $h$ on $[\pi/6,\pi/4]$.

We use the Gauss hypergeometric function
\[
 {}_2F_1(a,b;c;z)=\sum_{n\ge0}
 \frac{(a)_n(b)_n}{(c)_n n!}z^n
 \qquad(|z|<1,\ c\notin\{0,-1,-2,\ldots\}).
\]
For convenience, we put
\begin{equation}\label{eq:ABC}
 \begin{aligned}
 \mathcal A(z)&={}_2F_1(1/4,1/2;3/4;z),\\
 f(x)&=\sqrt x\,{}_2F_1(3/4,1/2;5/4;x^2),\\
 \mathcal C(z)&={}_2F_1(1/4,1/4;1;z).
 \end{aligned}
\end{equation}

\begin{lemma}\label{lem:ref}
For $0\le x\le\rho$ take $w=2\sqrt x/(1+x)$ as in
\eqref{eq:x}. Let $K_\pm=K((1\pm w)/2)$, $H=K_-+K_+$ and
$G=K_+-K_-$. Then
\begin{equation}\label{eq:HG}
 H=2K_0\sqrt{1+x}\,\mathcal A(x^2)\quad\text{and}\quad
 G=2G_0\sqrt{1+x}\,f(x).
\end{equation}
\end{lemma}

\begin{proof}
The binomial expansion in the defining integral of $K$ gives
$K(m)=(\pi/2){}_2F_1(1/2,1/2;1;m)$. Thus $K$ satisfies the
hypergeometric equation \cite[Eq.~15.10.1]{DLMF}
\begin{equation}\label{eq:ode}
 m(1-m)K''(m)+(1-2m)K'(m)-\frac14K(m)=0.
\end{equation}
With $m=(1\pm w)/2$ this becomes
$(1-w^2)Y''-2wY'-Y/4=0$. The coefficients of
$Y=\sum_{n\ge0}a_n w^n$ satisfy
$(n+1)(n+2)a_{n+2}=(n+1/2)^2a_n$. Since $H$ is even,
$G$ is odd, $H(0)=2K_0$ and $G'(0)=G_0$, we obtain
\begin{align*}
 H=2K_0\,{}_2F_1(1/4,1/4;1/2;w^2)\quad\text{and}\quad
 G=G_0w\,{}_2F_1(3/4,3/4;3/2;w^2).
\end{align*}
For $a=1/4,3/4$ set $b=1/2$ and $z=x^2$ in
\cite[Eq.~15.8.21]{DLMF}. This gives, with $x=0$ included by continuity,
\[
 {}_2F_1\left(a,a;2a;\frac{4x}{(1+x)^2}\right)
 =(1+x)^{2a}{}_2F_1(a,1/2;a+1/2;x^2).
\]
In view of \eqref{eq:x}, this gives \eqref{eq:HG}.
\end{proof}

Put
\begin{equation}\label{eq:spec}
 q=\rho^2,\qquad d=\sqrt{1-q},\qquad s=\frac{1-d}2.
\end{equation}
Thus $q=4s(1-s)$ with $0<s<1/2$. Taking $a=b=1/2$ and $z=s$
in \cite[Eq.~15.8.18]{DLMF} and differentiating gives
\begin{equation}\label{eq:Cq}
 \mathcal C(q)=\frac2\pi K(s)\quad\text{and}\quad
 q\mathcal C'(q)=\frac{q}{2\pi d}K'(s).
\end{equation}
Indeed, the first identity holds for all $0<s<1/2$, and
$dq/ds=4(1-2s)$.

\begin{lemma}
With the notation in \eqref{eq:ABC} and \eqref{eq:spec}, we have\label{lem:abel}
\begin{align}
 \int_0^\rho\frac{\mathcal A(x^2)}{\sqrt{x(\rho-x)}}\dd x
   &=\pi\mathcal C(q),\label{eq:mean}\\
 \int_0^\rho\frac{x^2\mathcal A'(x^2)}{\sqrt{x(\rho-x)}}\dd x
   &=\pi q\mathcal C'(q),\label{eq:dmean}\\
 \int_0^\rho\frac{f'(x)}{\sqrt{\rho-x}}\dd x
   &=\frac{\pi}{2d}\mathcal C(q).\label{eq:odd}
\end{align}
\end{lemma}

\begin{proof}
The common moment is
\[
 \int_0^\rho\frac{x^{2n}}{\sqrt{x(\rho-x)}}\dd x
 =\rho^{2n}\Bfun(2n+1/2,1/2)
 =\pi q^n\frac{(1/4)_n(3/4)_n}{(1/2)_n n!}.
\]
Multiplication by the coefficient of $x^{2n}$ in $\mathcal A(x^2)$
gives $\pi q^n(1/4)_n^2/(n!)^2$. This proves \eqref{eq:mean},
and multiplying by $n$ gives \eqref{eq:dmean}.
Since $(5/4)_n=(4n+1)(1/4)_n$, we have
\[
 f'(x)=\frac1{2\sqrt x}\sum_{n\ge0}
 \frac{(3/4)_n(1/2)_n}{(1/4)_n n!}x^{2n}.
\]
The integral in \eqref{eq:odd} is
$(\pi/2){}_2F_1(3/4,3/4;1;q)$. Euler's transformation
\cite[Eq.~15.8.1]{DLMF} gives \eqref{eq:odd}.
All three integrations are justified by uniform convergence of the
power series on $0\le x\le\rho<1$ after removal of the common
integrable weight $1/\sqrt{x(\rho-x)}$.
\end{proof}

\begin{lemma}\label{lem:Ivalues}
Let $D_\rho=(2r-1)+(2r+1)\rho$. Then
\begin{equation}
 I_0=\frac{4K_0K(s)}{\sqrt{2+r}},\label{eq:I0K}
 \end{equation}
 and
 \begin{equation}
 I_1=\frac{4K_0}{\sqrt{2+r}}\left(2(r-1)K(s)+\frac{4rq}d K'(s)\right)
       +\frac{4G_0 D_\rho}{\sqrt{2+r}}\,\frac{K(s)}d.
 \label{eq:I1K}
\end{equation}
\end{lemma}

\begin{proof}
The reflected numerator for $I_0$ is $H$. By \eqref{eq:measure},
\eqref{eq:HG} and \eqref{eq:mean} we get
\[
 I_0=\frac{2\pi K_0}{\sqrt{2+r}}\mathcal C(q).
\]
Now \eqref{eq:Cq} gives \eqref{eq:I0K}.

For $I_1$ write $E_\pm=E((1\pm w)/2)$ and use a subscript $w$
for differentiation with respect to $w$. By \eqref{eq:legendre},
\[
 E_\pm=\frac{1\mp w}2K_\pm\pm y^2(K_\pm)_w.
\]
Since $\tan\phi=(1-w)/y$ and $\cot\phi=(1+w)/y$, the reflected
numerator is
\[
 2\left(2r\frac{1-w}y-1\right)E_-+
 2\left(2r\frac{1+w}y-1\right)E_+-H=P_H+P_G,
\]
where collecting terms in $H$ and $G$ gives
\[
 P_H=4rywH_w+(2ry-2)H\quad\text{and}\quad
 P_G=wG+(4ry-2y^2)G_w.
\]
Let $I_H$ and $I_G$ denote their integrals over $[\pi/6,\pi/4]$
with respect to $\mu$. Substitution of \eqref{eq:x} and
\eqref{eq:HG} gives
\begin{align*}
 \frac{P_H}{\sqrt{1+x}}
 &=4K_0\big((r-1)\mathcal A(x^2)+8rx^2\mathcal A'(x^2)\big),\\
 \frac{P_G}{\sqrt{x(1+x)}}
 &=2G_0\big((2r+1)f(x)+2D_x f'(x)\big),
\end{align*}
where $D_x=(2r-1)+(2r+1)x$. Thus \eqref{eq:measure} and
Lemma~\ref{lem:abel} yield
\[
 I_H=\frac{4\pi K_0}{\sqrt{2+r}}
 \big((r-1)\mathcal C(q)+8rq\mathcal C'(q)\big).
\]
To evaluate $I_G$, observe that
\[
 \frac{(2r+1)f(x)+2D_x f'(x)}{\sqrt{\rho-x}}
 =\frac{2D_\rho f'(x)}{\sqrt{\rho-x}}
 -2(2r+1)\frac{d}{dx}\big(f(x)\sqrt{\rho-x}\big).
\]
Integrate first over $[\varepsilon,\rho-\varepsilon]$ and
let $\varepsilon\downarrow0$. Here $f(x)=O(\sqrt x)$ and
$f'(x)=O(x^{-1/2})$ at zero, while $f$ and $f'$ are bounded at
$\rho$. All terms are integrable, and the contribution from
the total derivative tends to zero. Hence
\[
 I_G=\frac{4G_0D_\rho}{\sqrt{2+r}}
 \int_0^\rho\frac{f'(x)}{\sqrt{\rho-x}}\dd x
 =\frac{4G_0D_\rho}{\sqrt{2+r}}\,\frac{K(s)}d.
\]
As $I_1=I_H+I_G$, \eqref{eq:Cq} gives \eqref{eq:I1K}.
\end{proof}

\subsection{The cubic transformation and the final evaluations}
\label{sec:cubic}

We give a proof of the classical transformation of degree three
in the parametrization needed here. For Ramanujan's modular equations
of degree three and the corresponding multiplier, one may consult Berndt \cite[Chapter~19, Entry~5]{Berndt}.

\begin{lemma}\label{lem:cubic}
Let $0<p<1$, and put
\[
 a(p)=\frac{p(p+2)^3}{(1+2p)^3}\quad\text{and}\quad
 b(p)=\frac{p^3(p+2)}{1+2p}.
\]
Then
\begin{equation}\label{eq:cubic}
 K(a(p))=(1+2p)K(b(p)).
\end{equation}
\end{lemma}

\begin{proof}
Write $m=1+2p$. Then we have
\begin{equation}\label{eq:abdiff}
 a'(p)=\frac{2(1-p)^2(p+2)^2}{m^4}\quad\text{and}\quad
 b'(p)=\frac{6p^2(p+1)^2}{m^2}.
\end{equation}
Both $a$ and $b$ increase from $0$ to $1$.
For $h=a,b$, equation \eqref{eq:ode} shows that $U=K(h(p))$
satisfies $U''=A_hU'+B_hU$, where
\[
 A_h=\frac{h''}{h'}-\frac{h'(1-2h)}{h(1-h)}\quad\text{and}\quad
 B_h=\frac{(h')^2}{4h(1-h)}.
\]
Substitution gives
\begin{align*}
 A_a&=-\frac{2(p^2+p+1)(2p^2+2p-1)}{p(p-1)(p+1)(p+2)m},
 &B_a&=\frac{(1-p)(p+2)}{p(p+1)m^2},\\
 A_b&=-\frac{2m(p^2+p-1)}{p(p-1)(p+1)(p+2)},
 &B_b&=\frac{9p(p+1)}{(1-p)(p+2)m^2}.
\end{align*}
It follows that $4+mA_b=mA_a$ and $mB_b=2A_a+mB_a$.
Since $m'=2$, these are exactly the identities which make
$V=mK(b(p))$ a solution of $V''=A_aV'+B_aV$.

Both sides of \eqref{eq:cubic} are analytic at $p=0$ and equal
$\pi/2$ there. Also, $A_a=-1/p+O(1)$ and $B_a=2/p+O(1)$ as
$p\to0$. If the difference had leading term $cp^j$ for $j\ge1$,
then the coefficient of $p^{j-2}$ in the differential equation
would give $j^2c=0$. Thus the two functions agree near $0$, and
hence throughout $(0,1)$ by analyticity.
\end{proof}

\begin{lemma}\label{lem:special}
Let $s,q,d$ be as in \eqref{eq:spec}, and put
$\delta=2-r$ and $M=3^{3/4}/\sqrt{2+r}$. Then
\begin{equation}\label{eq:special}
 MK(s)=K_0\quad\text{and}\quad
 2(r-1)K(s)+\frac{4rq}d K'(s)=(r+1)G_0.
\end{equation}
\end{lemma}

\begin{proof}
Let $T=M^2=3r\delta=6r-9$ and $p_0=(M-1)/2$.
Then $1<T<9$, $0<p_0<1$ and $T^2+18T-27=0$. By substitution,
\begin{align*}
 a(p_0)-\frac12&=\frac{(M-1)(M+3)^3-8M^3}{16M^3}
             =\frac{T^2+18T-27}{16M^3}=0,\\
 1-2b(p_0)&=\frac{8M-(M-1)^3(M+3)}{8M}=\frac{3(T-1)}M.
\end{align*}
Since $\rho=\delta^2$, $T-1=2(r-1)\delta$ and
$(r-1)^2=2\delta$, we have
\[
 d^2=1-\delta^4=8r\delta^2=\frac{9(T-1)^2}T.
\]
Taking the positive square root gives $1-2b(p_0)=d$, so
$b(p_0)=s$. Lemma~\ref{lem:cubic} now gives $K_0=MK(s)$.

By \eqref{eq:abdiff},
\[
 a'(p_0)=\frac{(9-T)^2}{8T^2}=2+r\quad\text{and}\quad
 b'(p_0)=\frac{3(T-1)^2}{8T}=\frac{d^2}{24}=\frac{\delta^2}r.
\]
In particular, as $dM=3(T-1)=6(r-1)\delta$,
\[
 \frac{q}{dM b'(p_0)}=\frac{r\delta}{6(r-1)}=\frac{r-1}{4r}.
\]
Differentiating \eqref{eq:cubic} at $p=p_0$ yields
\[
 (2+r)G_0=2K(s)+M b'(p_0)K'(s).
\]
Multiply by $r-1$ and use $(r-1)(2+r)=r+1$ to obtain the
second identity in \eqref{eq:special}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:W}]
By \eqref{eq:I0K} and \eqref{eq:special},
\[
 I_0=\frac{4K_0^2}{M\sqrt{2+r}}=\frac4{3^{3/4}}K_0^2.
\]
Thus \eqref{eq:S01} gives \eqref{eq:Wu}. For the weighted
integral, with $\delta$ and $M$ as in Lemma~\ref{lem:special},
note that
\[
 D_\rho=(2r-1)+(2r+1)\delta^2=6r\delta\quad\text{and}\quad
 \frac{D_\rho}{dM}=\frac r{r-1}=\frac{r(r+1)}2.
\]
Hence \eqref{eq:I1K} and \eqref{eq:special} give
\begin{align*}
 I_1&=\frac{4K_0G_0}{\sqrt{2+r}}
       \left(r+1+\frac{D_\rho}{dM}\right)
     =(4\sqrt2+2\sqrt6)K_0G_0,
\end{align*}
where we used $(r+1)^2=2(2+r)$. Finally, by Legendre's relation
in \eqref{eq:legendre},
\[
 S_1=\frac{3^{3/4}}{\pi^2}I_1
 =\frac{3^{3/4}\sqrt2(2+\sqrt3)}{\pi}
 =\frac{\sqrt{72+42\sqrt3}}{\pi}.
\]
This proves \eqref{eq:Wt}.
\end{proof}

\section{Proof of Theorem~\ref{thm:pi2}}\label{sec:pi2}

Throughout this section, we let $x,y\in\N$, $n=x+y$, 
\[
 h=\tfrac12\ \ \t{and}\ \ c_j=\frac{(h)_j}{j!}=4^{-j}\binom{2j}j.
\]
Write $\Delta_v f=f(\ldots,v+1,\ldots)-f(\ldots,v,\ldots)$,
with the other independent variables fixed. In particular, a shift in $x$ or
$y$ also shifts $n$. We give explicit certificates for both double
sums in the spirit of Wilf and Zeilberger \cite{WZ,WZmulti}.

\subsection{The first series}
We first derive a convolution for $b_n$. Recall $\mathcal C$
from \eqref{eq:ABC}. Apply Euler's transformation with
$a=b=3/4$, $c=1$, and Clausen's identity with $a=b=1/4$
\cite[Eqs.~15.8.1 and 16.12.2]{DLMF}. Since
$\binom{-a}{j}=(-1)^j(a)_j/j!$, we obtain, for $|z|<1$,
\begin{align*}
 \sum_{n\ge0} b_nz^n
 =\mathcal C(z)\,{}_2F_1(3/4,3/4;1;z)
 =(1-z)^{-h}\mathcal C(z)^2
  =(1-z)^{-h}\sum_{j\ge0}c_j^3z^j.
\end{align*}
Thus $b_n=\sum_{x+y=n}c_x^3c_y$. Since $0<c_j\le1$, the series
in \eqref{eq:pi2a} converges absolutely and equals
\begin{equation}\label{eq:p2conv}
 \sum_{x,y\ge0}(-1/8)^n c_n^2 c_x^3c_y(18n^2+7n+1).
\end{equation}

We shift the two factors $(h)_n$ in $c_n^2$ in opposite directions
so that all terms of positive degree vanish at $s=h$. For
$\Rea s>-h$, put $t=s+h$, $u=x+h$ and define
\begin{align*}
 F_s(x,y)&=\frac{2^{-s}\Gamma(t)^2}{\pi\Gamma(1+s)^2}
 \left(-\frac18\right)^n
 \frac{(1-t)_n(t)_n}{(n!)^2}\,
 \frac{(h)_x^3}{x!(1+s)_x^2}\,c_y,\\
 P_s(x,y)&=18n^2+7n+1+s(8x+6n+2),\\
 \mathcal S(s)&=\sum_{x,y\ge0} F_s(x,y)P_s(x,y).
\end{align*}
Then \eqref{eq:p2conv} is $\mathcal S(0)$. Let $F_s^*(x,y)$ be
obtained from $F_s(x,y)$ by replacing $(1-t)_n$ by $-(-t)_n/t$.
The identity
\[
 (n-t)F_s^*(x,y)=F_s(x,y)
\]
holds even when $n=t$, since $\Rea t>0$ and
$(n-t)(-t)_n=-t(1-t)_n$.

On any compact subset of this half-plane both $F_s$ and $F_s^*$
are $O(8^{-n}(n+1)^m)$ for some $m$. Indeed, for bounded $a$,
$|(a)_j|/j!$ is bounded by a product of factors $1+C/i$ for
$1\le i\le j$, and $|(1+s)_x|\ge(h)_x$. Thus $\mathcal S$ is
holomorphic, and polynomial factors in $x,y$ preserve normal
convergence.

\begin{lemma}\label{lem:pi2period}
For $\Rea s>-h$, we have $\mathcal S(s+1)=\mathcal S(s)$.
\end{lemma}
\begin{proof}
Set
\begin{align*}
 A&=8t^2+4(n-t)(3n+4t+u-1),\\
 B&=4\big[4n^2(u+t)^2+2t^2(n^2-nu-u^2)+(n-t)u^3\big].
\end{align*}
We claim that
\begin{equation}\label{eq:p2cert1}
 \Delta_s(F_sP_s)=
 \Delta_x(xA F_s^*)+
 \Delta_y\left(\frac{yB F_s^*}{(u+t)^2}\right).
\end{equation}
To verify this, use $(a)_{j+1}=(a+j)(a)_j$ and
$\Gamma(a+1)=a\Gamma(a)$ to obtain
\begin{align*}
 F_{s+1}(x,y)&=-\frac{t^2(n+t)}{2(u+t)^2}F_s^*(x,y),\\
 F_s^*(x+1,y)&=-\frac{u^3(n+t)}{8(x+1)(n+1)^2(u+t)^2}F_s(x,y),\\
 F_s^*(x,y+1)&=-\frac{(y+h)(n+t)}{8(y+1)(n+1)^2}F_s(x,y).
\end{align*}
Write $J=(n+1)\big(2(u+t)^2+t^2\big)-4tu(u+t)$.
In the following formulas the shift in $A(x+1,y)$ increases
both $n$ and $u$ by one, whereas that in $B(x,y+1)$ increases
only $n$. Expanding with $y+h=n+1-u$ and $s=t-h$ gives
$$u^3A(x+1,y)+(y+h)B(x,y+1)=8(n+1)^2J$$
and
$$xA(u+t)^2+yB+(n^2-t^2)J=(n-t)(u+t)^2P_s+\tfrac12 t^2(n+t)P_{s+1}.$$
The first equality combines the two forward terms on the right of
\eqref{eq:p2cert1} into $-(n+t)JF_s/(u+t)^2$. The second gives
\eqref{eq:p2cert1} on using $F_s=(n-t)F_s^*$. In particular, no
division by a vanishing summand is required.

Sum \eqref{eq:p2cert1} over $0\le x,y\le N$. The lower boundary
terms vanish because of the factors $x,y$. For fixed $s$ the two
upper edges contribute $O_s(8^{-N}(N+1)^m)$ for some $m$, by the
bounds above and $|u+t|\ge h$. Letting $N\to\infty$ proves the lemma.
\end{proof}

\begin{proof}[Proof of \eqref{eq:pi2a}]
For arbitrary $s\in\C$ define $\mathcal S(s)$ by $\mathcal S(s+j)$
with an integer $j\ge0$ large enough that $\Rea(s+j)>-h$.
Lemma~\ref{lem:pi2period} makes the definition independent of $j$,
and locally the same $j$ works. This gives an entire function of
period one. In the strip $0\le\Rea s\le1$ the beta integral gives
\[
 \left|\frac{\Gamma(s+h)}{\Gamma(s+1)}\right|
 =\frac{|\Bfun(s+h,h)|}{\Gamma(h)}
 \le\frac{\Bfun(h,h)}{\Gamma(h)}=\sqrt\pi.
\]
Also $|(1+s)_x|\ge x!$ and $|(h\pm s)_n|\le(1+|s|)_n$.
There are $n+1$ terms on the $n$th diagonal and
$|P_s|\ll(1+|s|)(n+1)^2$. Since $(n+1)^3\ll2^n$,
\begin{align*}
 |\mathcal S(s)|
 &\ll (1+|s|)\sum_{n\ge0}\left(\frac{(1+|s|)_n}{2^n n!}\right)^2\\
 &\le (1+|s|)\left(\sum_{n\ge0}\frac{(1+|s|)_n}{2^n n!}\right)^2
 =(1+|s|)4^{1+|s|}.
\end{align*}
Define $U$ on $\C\setminus\{0\}$ by $U(e^{2\pi\ii s})=\mathcal S(s)$.
Periodicity makes $U$ single-valued, and local logarithms show that
it is holomorphic. On either circle $|w|=e^{\pm2\pi T}$ we can take
$0\le\Rea s\le1$, $|\Ima s|=T$, so $|U(w)|\ll(1+T)4^T$.
For an integer $m\ne0$, apply Cauchy's estimate for the Laurent
coefficient $[w^m]U$ on the larger circle if $m>0$ and the smaller
one if $m<0$. We obtain
\[
 |[w^m]U|\ll(1+T)e^{(\log4-2\pi|m|)T}\longrightarrow0.
\]
Thus $U$ and $\mathcal S$ are constant. At $s=h$ only
$x=y=0$ contributes, so
\[
 \mathcal S(0)=\mathcal S(h)=\frac{2\cdot2^{-1/2}}{\pi\Gamma(3/2)^2}
 =\frac{4\sqrt2}{\pi^2}.\qedhere
\]
\end{proof}

\subsection{A difference identity for the Domb series}
For $k\in\N$, put $\lambda_k=c_k^2c_{2k}$ and define
\begin{align*}
 g_k(x,y)&=\lambda_k\left(-\frac14\right)^n
 \frac{(h)_x(k+h)_y(h)_n(2k+h)_n}
      {x!(k+1)_x^2(y!)^2(k+1)_y},\\
 Q_k(x,y)&=40n^2+26n+5+k(84x+76y+26+24k).
\end{align*}
Since $D(n)=4^n\sum_{x+y=n}\binom nx^2 c_xc_y$, we have
\begin{equation}\label{eq:p2diag}
 \sum_{x+y=n}g_0(x,y)=\frac{\binom{2n}n^{\!2}D(n)}{(-256)^n}.
\end{equation}
We shall first work inside the domain of absolute convergence and
later recover the ordinary sum in \eqref{eq:pi2b}.

Put $a=x+k+1$, $b=y+k+1$, $d=n+2k+h$. For fixed $k$ write
$L=L(x,y)$ and $M=M(x,y)$, where
\begin{gather*}
 L=48k^2+28kx+84ky+62k+28xy+30x+36y^2+48y+11,\\
 M=-2\big(24k^2+34kx+22ky+27k+10x^2+18xy+13x+4y^2+16y+3\big).
\end{gather*}
The second certificate is
\begin{equation}\label{eq:p2cert2}
 \Delta_k(g_k Q_k)
 =\Delta_x\left(\frac{xL}{b}g_k\right)
  +\Delta_y\left(\frac{y^2M}{a^2}g_k\right).
\end{equation}
Indeed, the three shift ratios are
\begin{align*}
 \frac{g_{k+1}(x,y)}{g_k(x,y)}
 &=\frac{(y+k+h)d(d+1)}{4a^2b},\\
 \frac{g_k(x+1,y)}{g_k(x,y)}
 &=-\frac{(x+h)(n+h)d}{4(x+1)a^2},\\
 \frac{g_k(x,y+1)}{g_k(x,y)}
 &=-\frac{(y+k+h)(n+h)d}{4(y+1)^2b}.
\end{align*}
For clarity, in the first ratio the change of the rising factorials
apart from $\lambda_k$ contributes
\[
 \frac{y+k+h}{k+h}\,
 \frac{d(d+1)}{(2k+h)(2k+h+1)}
 \frac{(k+1)^3}{a^2b}.
\]
Multiplying by
\[
 \frac{\lambda_{k+1}}{\lambda_k}
 =\frac{(k+h)^2(2k+h)(2k+h+1)}{(k+1)^2(2k+1)(2k+2)}
\]
gives the stated quotient since $2k+1=2(k+h)$.
Since $b$ is independent of $x$ and $a$ of $y$, multiplication of
\eqref{eq:p2cert2} by $4a^2b/g_k$ reduces it to
\begin{align*}
 &(y+k+h)d(d+1)Q_{k+1}-4a^2bQ_k\\
 &\quad=-(n+h)d\big[(x+h)L(x+1,y)+(y+k+h)M(x,y+1)\big]\\
 &\qquad\quad -4xa^2L-4y^2bM.
\end{align*}
This polynomial identity follows by expansion with $n=x+y$.
For an alternative finite check, each of the two polynomial
identities in Lemma~\ref{lem:pi2period} and the one above has
degree at most five in each variable. Successive univariate
interpolation therefore reduces each check to the grid
$\{0,1,\ldots,5\}^3$ in $(s,x,y)$ or $(k,x,y)$, respectively.

\subsection{A beta integral and the boundary terms}
For $p,q>0$ let $\operatorname{Beta}(p,q)$ be the law on $(0,1)$ with
probability density $v^{p-1}(1-v)^{q-1}/\Bfun(p,q)$.
Its $j$th moment is $(p)_j/(p+q)_j$. We use $\mathbb E$ for
integration with respect to the indicated probability laws.

For each fixed $k$ take independent variables $X,U^2,Y,V^2$ with
\begin{align*}
 X,U^2\sim\operatorname{Beta}(h,k+h),\ \ 
 Y\sim\operatorname{Beta}(k+h,h),\ \ 
 V^2\sim\operatorname{Beta}(h,h).
\end{align*}
Give $U$ and $V$ independent equiprobable signs, independent of the
four variables above. Set
\[
 A=\sqrt X\,U,\qquad B=\sqrt Y\,V,\qquad
 f_k(v)=(1+v^2/4)^{-2k-h}.
\]
For $0\le z,w<1$, we claim that
\begin{equation}\label{eq:p2int}
 \Phi_k(z,w):=\sum_{x,y\ge0}g_k(x,y)z^xw^y
 =\lambda_k\mathbb E\big[f_k(\sqrt z\,A+\sqrt w\,B)\big].
\end{equation}
In fact,
\[
 \mathbb E[A^{2x}]=\frac{(h)_x^2}{(k+1)_x^2}\ \ \t{and}\ \ 
 \mathbb E[B^{2y}]=\frac{(k+h)_y(h)_y}{(k+1)_y\,y!}.
\]
In the binomial expansion only even powers of each variable survive
integration. The coefficient of $z^xw^y$ on the right is therefore
\[
 \lambda_k\left(-\frac14\right)^n\frac{(2k+h)_n}{n!}
 \binom{2n}{2x}\mathbb E[A^{2x}]\,\mathbb E[B^{2y}].
\]
This equals $g_k(x,y)$ since $(2j)!=4^jj!(h)_j$. The expansion
is absolutely integrable even with weights polynomial in $x,y$.
Indeed, for a weight of degree $m$ the sum of absolute values at
degree $n$ is bounded by a constant times
\[
 (n+1)^m\frac{(2k+h)_n}{n!}
 \left(\frac{(\sqrt z+\sqrt w)^2}{4}\right)^n,
\]
which is summable in $n$.

Let $D_z=z\partial_z$ and $D_w=w\partial_w$. For fixed $k$ the
right side of \eqref{eq:p2int} and all its Euler derivatives extend
continuously to $[0,1]^2$. Indeed, in variables $p=\sqrt z$ and
$q=\sqrt w$ the operators are $(p/2)\partial_p$ and
$(q/2)\partial_q$. Every derivative of $f_k$ is bounded on $[-2,2]$,
and $|A|,|B|\le1$, so differentiation under the integral is valid.
We use these continuous extensions to define the boundary value
below. We do not assume convergence of the differentiated double
series at $(1,1)$. Put
\begin{equation}\label{eq:p2value}
 J_k=\left.Q_k(D_z,D_w)\Phi_k(z,w)\right|_{z=w=1}.
\end{equation}

\begin{lemma}\label{lem:p2constant}
We have $J_{k+1}=J_k$ for all $k\in\N$.
\end{lemma}
\begin{proof}
Multiply \eqref{eq:p2cert2} by $r^{x+y}$ with $0<r<1$ and sum over
$x,y\ge0$. All sums converge absolutely by the preceding estimate.
The factors $x$ and $y^2$ make the lower boundary terms zero.
Reindexing the two forward terms gives the right-hand side
\begin{equation}\label{eq:p2edges}
 (r^{-1}-1)\sum_{x,y\ge0}g_k(x,y)r^{x+y}
 \left(\frac{xL}{y+k+1}+\frac{y^2M}{(x+k+1)^2}\right).
\end{equation}
Indeed, if $H(0)=0$ and the sums converge absolutely, then
\[
 \sum_{j\ge0}r^j\big(H(j+1)-H(j)\big)
 =(r^{-1}-1)\sum_{j\ge0}r^jH(j).
\]
The two parts of the sum multiplying $r^{-1}-1$ in
\eqref{eq:p2edges} are the values at $z=w=r$ of
\begin{align*}
 &D_z L(D_z,D_w)\int_0^1 v^k\Phi_k(z,vw)\dd v,\\
 &D_w^2 M(D_z,D_w)\int_0^1 v^k(-\log v)\Phi_k(vz,w)\dd v,
\end{align*}
respectively. This follows by integrating the monomials, since
\[
 \int_0^1 v^{j+k}\dd v=\frac1{j+k+1},\qquad
 \int_0^1 v^{j+k}(-\log v)\dd v=\frac1{(j+k+1)^2}.
\]
Both expressions are bounded uniformly in $r$ for fixed $k$.
Indeed, the Euler derivatives of order at most four are bounded
on the closed square, and both weights are integrable. Thus
\eqref{eq:p2edges} tends to zero as $r\uparrow1$. The left-hand
side tends to $J_{k+1}-J_k$ by \eqref{eq:p2value}. This limit
is taken separately for each fixed $k$.
\end{proof}

\subsection{Ordinary convergence of the Domb series}
We next show that $J_0$ is the sum in \eqref{eq:pi2b} in the
stated order. Take $k=0$ in \eqref{eq:p2int} and introduce an
independent variable $T\sim\operatorname{Beta}(h,h)$. Put
$Z=T(A+B)^2/4$, so that $0\le Z\le1$. For $0\le r<1$, the geometric series gives
$$\mathbb E[(1+rvT)^{-1}]=\sum_{n\ge0}c_n(-rv)^n=(1+rv)^{-h}$$
for $0\le v\le1$. Take $v=(A+B)^2/4$ and average to obtain
\begin{equation}\label{eq:p2moment}
 \Phi_0(r,r)=\mathbb E\!\left[\frac1{1+rZ}\right]\ \ \text{and}\ \ 
 \frac{\binom{2n}n^{\!2}D(n)}{256^n}=\mathbb E[Z^n].
\end{equation}
The second equality follows from \eqref{eq:p2diag} by comparing
coefficients of $r^n$.

Write $(V_1,\ldots,V_5)=(T,X,U^2,Y,V^2)$. These independent
variables have the common density $1/(\pi\sqrt{v(1-v)})$.
Using $(A+B)^2/4\le(A^2+B^2)/2$ and
$1-ab\ge(2-a-b)/2$ for $a,b\in[0,1]$, we obtain
\[
 1-Z\ge\frac{1-T}{2}+\frac{1-XU^2+1-YV^2}{4}
 \ge\frac18\sum_{j=1}^5(1-V_j).
\]
It follows from $Z^n\le e^{-n(1-Z)}$ that
\[
 \mathbb E[Z^n]\le
 \left(\int_0^1\frac{e^{-n(1-v)/8}}{\pi\sqrt{v(1-v)}}\dd v\right)^5
 =O(n^{-5/2}).
\]
Indeed, on $(0,1/2)$ the integral is $O(e^{-n/16})$ and on
$(1/2,1)$ the substitution $u=n(1-v)$ gives $O(n^{-1/2})$.
Conversely, the event that $U,V$ have the same sign and all five
$V_j$ exceed $1-1/n$ has probability at least
$\tfrac12(2/(\pi\sqrt n))^5$ for $n\ge2$.
On this event $Z\ge(1-1/n)^3$. Thus $Z^n\ge e^{-6}$, since
$\log(1-1/n)\ge-1/(n-1)$. Consequently $\mathbb E[Z^n]$ is bounded above and below by positive
constant multiples of $n^{-5/2}$. The absolute values of the terms
in \eqref{eq:pi2b} are thus comparable to $n^{-1/2}$.

Put $q(d)=40d^2+26d+5$, $\vartheta=r\partial_r$ and
$\mu_j=\mathbb E[Z^j]$. Along the diagonal $\vartheta$ acts as
$D_z+D_w$, and $Q_0(x,y)=q(x+y)$. The function $(1+rZ)^{-1}$
and its first two Euler derivatives are bounded uniformly for
$0\le r,Z\le1$. Thus \eqref{eq:p2value} and \eqref{eq:p2moment}
give
\[
 J_0=\left.\mathbb E\big[q(\vartheta)(1+rZ)^{-1}\big]\right|_{r=1}.
\]
For $m=N+1$, apply $q(\vartheta)$ to the finite identity
\[
 \frac1{1+rZ}=\sum_{n=0}^N(-rZ)^n+\frac{(-rZ)^m}{1+rZ}.
\]
In the last term, pulling out $(-rZ)^m$ replaces $\vartheta$ by
$m+\vartheta$. At $r=1$ the differentiated remainder is exactly
\[
 (-Z)^m\left(\frac{q(m)}{1+Z}
   -\frac{(80m+26)Z}{(1+Z)^2}
   +\frac{40Z(Z-1)}{(1+Z)^3}\right).
\]
Its absolute value is at most $C m^2 Z^m$ with $C$ independent
of $m,Z$. Taking expectations gives
\begin{equation}\label{eq:p2tail}
 J_0-\sum_{n=0}^N(-1)^n q(n)\mu_n=O(N^{-1/2}).
\end{equation}
This proves conditional convergence in the stated order.
In fact the remainder in \eqref{eq:p2tail} equals
$(-1)^m q(m)\mu_m/2+O(m^{-3/2})$. Indeed,
\[
 0\le\mathbb E\left[\frac{Z^m}{1+Z}\right]-\frac{\mu_m}2
 \le\frac12\mathbb E[(1-Z)Z^m]
 \le\frac{\mu_{\lfloor m/2\rfloor}}m,
\]
since $(1-Z)Z^{m/2}\le2/m$. The other two terms in the exact
remainder contribute $O(m\mu_m)$.

\subsection{Evaluation of the common value}
\begin{proof}[Proof of \eqref{eq:pi2b}]
By Lemma~\ref{lem:p2constant} and \eqref{eq:p2tail} it suffices to
evaluate $\lim_{k\to\infty}J_k$. For $k\ge1$ let $W=A+B$ and
$\mathcal D=D_z+D_w$. We have
\[
 Q_k(D_z,D_w)=24k^2+26k+5+(76k+26)\mathcal D
                    +40\mathcal D^2+8kD_z.
\]
At $z=w=1$, applying $\mathcal D$, $\mathcal D^2$ and $D_z$ to
the integrand $f_k(\sqrt z\,A+\sqrt w\,B)$ gives, respectively,
\[
 \frac{Wf_k'(W)}2,\qquad
 \frac{Wf_k'(W)+W^2f_k''(W)}4,\qquad
 \frac{Af_k'(W)}2.
\]
To estimate these terms set $\nu=2k+h$ and $p=1+v^2/4$. Then
\[
 f_k'(v)=-\frac{\nu v}2p^{-\nu-1},\qquad
 f_k''(v)=-\frac\nu2 p^{-\nu-1}
       +\frac{\nu(\nu+1)v^2}4p^{-\nu-2}.
\]
For $|v|\le2$, $\log p\ge v^2/8$, whence $p^{-\nu}\le e^{-kv^2/4}$.
It follows, by putting $u=\sqrt k\,v$, that uniformly on this interval
\begin{equation}\label{eq:p2bounds}
 |vf_k'(v)|+|v^2f_k''(v)|\ll1,\quad
 |f_k'(v)|\ll\sqrt k,\quad |f_k''(v)|\ll k.
\end{equation}
We have $\mathbb E[A^2]=1/(4(k+1)^2)$, so by Cauchy--Schwarz
$\mathbb E[|A|]\ll k^{-1}$. Hence
$4k|\mathbb E[Af_k'(W)]|\ll\sqrt k$. By \eqref{eq:p2bounds} the two terms with
$\mathcal D$ and $\mathcal D^2$ contribute $O(k)$ and $O(1)$,
respectively, before multiplication by $\lambda_k$.
Also $0<f_k\le1$, so the term with coefficient $26k+5$ contributes
$O(k)$. Thus
\begin{equation}\label{eq:p2leading}
 J_k=\lambda_k\big(24k^2\mathbb E[f_k(W)]+O(k)\big).
\end{equation}

We compare $W$ with $V$ under the probability law for each $k$.
Put $\delta=W-V=A+(\sqrt Y-1)V$. The beta moments give
\[
 \mathbb E[1-Y]=\frac1{2(k+1)}\ \ \text{and}\ \ 
 \mathbb E[(1-Y)^2]=\frac3{4(k+1)(k+2)}.
\]
As $0\le1-\sqrt Y\le1-Y$ and $|V|\le1$, we have
$\mathbb E[\delta^2]\le2\mathbb E[A^2]+2\mathbb E[(1-Y)^2]=O(k^{-2})$.
Also $A$ has mean zero and is independent of $V$. By independence
of $Y$ and $V$ and \eqref{eq:p2bounds},
\[
 \mathbb E[f_k'(V)\delta]
 =\mathbb E[\sqrt Y-1]\,\mathbb E[Vf_k'(V)]=O(k^{-1}).
\]
The segment joining $V$ to $W$ lies in $[-2,2]$. Taylor's theorem
and \eqref{eq:p2bounds} thus give
\[
 \mathbb E[f_k(W)]=\mathbb E[f_k(V)]+O(k^{-1})+O(k\mathbb E[\delta^2])
 =\mathbb E[f_k(V)]+O(k^{-1}).
\]

The law of $V^2$ is independent of $k$. Substituting $V^2=\sin^2 t$
in its beta integral, we get
\begin{align*}
 \sqrt k\,\mathbb E[f_k(V)]
 &=\frac{2\sqrt k}{\pi}\int_0^{\pi/2}
 \left(1+\frac{\sin^2 t}{4}\right)^{-2k-h}\dd t
 \to \frac2\pi\int_0^\infty e^{-u^2/2}\dd u
 =\sqrt{\frac2\pi}.
\end{align*}
Indeed, set $u=\sqrt k\,t$ and extend the integrand by zero outside
$[0,\pi\sqrt k/2]$. For fixed $u\ge0$,
$(2k+h)\log(1+\sin^2(u/\sqrt k)/4)\to u^2/2$.
Since $\sin t\ge2t/\pi$ on $[0,\pi/2]$, the exponential bound
above gives the integrable majorant $e^{-u^2/\pi^2}$.
This justifies the limit by dominated convergence.

Finally, the gamma quotient estimate \cite[Eq.~5.11.12]{DLMF}
gives $c_k=\Gamma(k+h)/(\sqrt\pi\,\Gamma(k+1))\sim(\pi k)^{-1/2}$.
By \eqref{eq:p2leading} and the comparison of $W$ with $V$,
\[
 J_k=24(k^{3/2}\lambda_k)\big(\sqrt k\,\mathbb E[f_k(V)]\big)
         +O(k\lambda_k).
\]
Since $k^{3/2}\lambda_k\to1/(\sqrt2\,\pi^{3/2})$ and
$k\lambda_k=O(k^{-1/2})$, we conclude that
\[
 J_0=\lim_{k\to\infty}J_k
 =\frac{24}{\sqrt2\,\pi^{3/2}}\sqrt{\frac2\pi}
 =\frac{24}{\pi^2}.\qedhere
\]
\end{proof}

\medskip
\noindent{\bf AI disclosure.} AI was used in preparing and checking this manuscript.
The author is responsible for its mathematical contents.

\end{document}